\documentclass[11pt,a4paper]{article}
\pdftrailerid{<4C495450335331303230323631323035> <4C495450335331303230323631323035>}
\usepackage[margin=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\usepackage{xcolor}
\usepackage{fancyhdr}
\hypersetup{pdftitle={Generalized Kernel Quotients and Sharp Local Regularity for a Singular Mixed-Derivative Operator},pdfsubject={LIT-P3 v1.0.0; mathematical preprint},pdfauthor={Atsuo Sadahiro}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]

\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{remark}\newtheorem{remark}[lemma]{Remark}
\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}\newcommand{\V}{\mathcal V}\newcommand{\K}{\mathcal K}\newcommand{\W}{\mathcal W}\newcommand{\norm}[1]{\lVert #1\rVert}\newcommand{\dd}{\,\mathrm d}\newcommand{\ii}{\mathrm i}\newcommand{\sgn}{\operatorname{sgn}}\newcommand{\supp}{\operatorname{supp}}\newcommand{\Span}{\operatorname{span}_{\C}}\newcommand{\loc}{\mathrm{loc}}
\title{Generalized Kernel Quotients and Sharp Local Regularity for a Singular Mixed-Derivative Operator}
\author{Atsuo Sadahiro}
\date{Version 1.0.0 --- 5 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For $c=1+e^2$, $e\in\R$, we study the distributional differential expression $P_c=\partial_x\partial_y+cxy/(x^2+y^2)^2$ on the punctured plane. In the separately even, locally square-integrable class extendible as distributions at the puncture, we prove that the algebraic kernel of $P_c^2$ modulo the kernel of $P_c$ has dimension two. Explicit complex-power representatives and logarithmic representatives at the repeated root yield an exact affine far-field slope range. A single centered transverse average characterizes membership in the first kernel at the sharp local Sobolev threshold $1/2$. Its truncated critical difference energy grows linearly for distinct roots and cubically for the quadratic logarithmic component at the repeated root. We compute the complete singular energy and prove convergence of the remaining finite part. Separately, the subquotient defined by axis-supported first outputs has dimensions $0,1,1,2$ in the four reflection sectors; this is not a classification of all odd-sector states. A counterexample shows why the one-strip test requires more than deck-even symmetry. The second-order expression is related on each open quadrant to a classical Euler--Poisson--Darboux-type equation; its square, however, transforms to a weighted composition, and our statements concern global distributional matching, not a quadrant Cauchy problem or a self-adjoint realization.
\end{abstract}

\section{Introduction and comparison with classical equations}
Let $\Omega=\R^2\setminus\{(0,0)\}$, $r=(x^2+y^2)^{1/2}$, and
\begin{equation}\label{eq:P}
 P=P_c=\partial_x\partial_y+v,\qquad v=\frac{cxy}{r^4},\qquad c=1+e^2,\quad e\in\R.
\end{equation}
The principal part is hyperbolic, and the coordinate axes are characteristic curves. All equations below are on $\Omega$, including the axes away from the puncture. The potential is smooth on this domain, so both $P$ and $P^2$ act unambiguously on distributions there. No product involving the singular potential at the removed origin is required. The equation $P^2g=0$ does not force $Pg=0$ in the class of locally square-integrable states; the central issue is to classify the difference and to find local tests for it.

The differential expression itself belongs to a classical family. On each open quadrant, introduce $s=x^2$, $t=y^2$, and write $g(x,y)=U(s,t)$. Define $a=4xy=4\sigma\sqrt{st}$, with $\sigma=\sgn(xy)$ fixed there. Direct differentiation gives
\begin{equation}\label{eq:epd}
 Pg=aLU,\qquad L=\partial_s\partial_t+\frac{c}{4(s+t)^2}.
\end{equation}
In variables $z=s+t$, $w=s-t$, $L=\partial_z^2-\partial_w^2+c/(4z^2)$. Also $c/4=\alpha(1-\alpha)$ with $\alpha=(1+\ii e)/2$. Substituting $U=z^\alpha V$ reduces $LU=0$ to $V_{zz}-V_{ww}+2\alpha V_z/z=0$. This is the Euler--Poisson--Darboux type, with generally complex parameter. Classical Riemann functions for such hyperbolic equations are reviewed in \cite[Sec.~2, Eqs.~(14)--(18)]{Zeitsch}; the potential in \eqref{eq:epd} is a specialization of the family in Eq.~(17) of that review. See also the historical references to Chaundy and Cohn there, and the general EPD entry \cite{EPD}. We do not claim novelty for the differential expression or its second-order Riemann function.

For clarity, the local Riemann function can be obtained directly. At $s_0,t_0>0$ set
\[
 \zeta=\frac{(s-s_0)(t-t_0)}{(s+t)(s_0+t_0)}.
\]
Differentiation yields $(s+t)^2\zeta_s\zeta_t=\zeta(1+\zeta)$ and $(s+t)^2\zeta_{st}=1+2\zeta$. Thus the Gauss hypergeometric equation shows that
\begin{equation}\label{eq:riemann}
 R={}_2F_1(\alpha,1-\alpha;1;-\zeta)
\end{equation}
solves $LR=0$ near the base point and is $1$ on the two characteristic sides. Uniqueness for the local characteristic problem follows, for example, by integrating the equation twice and iterating the resulting Volterra integral equation. This identifies the usual local Riemann function. It is included for comparison, not as a new result.

In contrast, the square of the original expression is
\begin{equation}\label{eq:weighted}
 P^2g=aL(aLU)=a^2L_1LU,\qquad
 L_1=L+\frac{1}{2t}\partial_s+\frac{1}{2s}\partial_t+\frac{1}{4st}.
\end{equation}
This is not just a difference in notation: for $U_*=z^{\alpha+2}/(4\alpha+2)$ one has $LU_*=z^\alpha$ and $L^2U_*=0$, but
\[
 a^2L_1LU_*=4(2\alpha+1)z^\alpha\neq0.
\]
Here $4\alpha+2\neq0$ and $2\alpha+1\neq0$ for real $e$. The example is smooth on each quadrant. Thus even the local square-kernel equations cannot be identified. Moreover, the flat area measure becomes $(4\sqrt{st})^{-1}\dd s\dd t$ on each quadrant. The transformation is a diffeomorphism only inside the quadrant and does not transfer distributional equations across the axes by itself. These differences delimit our comparison with classical second-order solutions. The puncture is also a conic singularity of a homogeneous expression; weighted asymptotic analysis for elliptic conic equations has a long history \cite{Kondratiev}, but our argument uses the actual characteristic Fourier recurrence rather than an elliptic indicial theorem. We use standard distributional continuation and the standard Gagliardo characterization of fractional Sobolev spaces \cite{Friedlander,DPV}.

Our contributions are a global, separately even algebraic quotient classification, its explicit representatives, a local endpoint detector, an exact finite-part energy expansion, and a separate classification of axis-supported outputs. We do not identify a Hilbert-space graph quotient, boundary condition, deficiency index, or an essentially self-adjoint realization. The comparison above is limited; historical priority of the global statements is not certified.

\section{Class of states and main results}
Put $u(t,\theta)=g(\exp(t)\cos\theta,\exp(t)\sin\theta)$, where in this and subsequent sections $t$ denotes the logarithmic radial variable rather than the quadrant coordinate in Section~1. Consider separately even $g\in L^2_{\loc}(\Omega)$, $P^2g=0$ distributionally, with either of the following origin conditions:
\begin{description}
 \item[(O1)] For some $C,\kappa\geq0$, $\norm{u}_{L^2([t,t+1]\times S^1)}\leq C\exp(-\kappa t)$ for $t\leq0$.
 \item[(O2)] The distribution of $g$ on a punctured disk is the restriction of some distribution on the full disk.
\end{description}
Let $\V$ denote this class and $\K=\{g\in\V:Pg=0\}$. Condition (O2) requires extendibility only, not the differential equation at the origin. In fact (O1) implies (O2): on a dyadic annulus of radius $\rho$ the flat $L^2$ norm is $O(\rho^{1-\kappa})$. Subtract from a test its Taylor polynomial at the origin through degree $M$, multiplied by a fixed smooth cutoff equal to one there. The $L^2$ norm of the remainder on that annulus is $O(\rho^{M+2})$, bounded by a finite test seminorm. Choose $M+3>\kappa$. The integral of $g$ against the remainder converges absolutely by summation over annuli and defines a distribution agreeing with $g$ away from the origin. Thus the disjunction of (O1) and (O2) defines a linear class (equivalently use (O2)). No upper growth condition at infinity is imposed.

\begin{theorem}[Quotient and representatives]\label{thm:A}
$\dim_{\C}(\V/\K)=2$. For $e\neq0$ two representatives are
\begin{equation}\label{eq:Gsimple}
 G_b=r^{1-\ii b}|xy|^{\ii b},\qquad b=e,-e.
\end{equation}
For $e=0$, set $\ell=\log(|xy|/r)$ and $\theta_q=\arctan(|y|/|x|)\in[0,\pi/2]$. Representatives are
\begin{equation}\label{eq:Gdouble}
 G_1=r\ell,\qquad G_2=r(\ell^2+\theta_q^2).
\end{equation}
The representatives are defined almost everywhere, are locally square integrable even at the origin, and have linearly independent first outputs. The quotient is algebraic.
\end{theorem}

\begin{theorem}[Affine far-field slope range]\label{thm:B}
Let $\V_{\rm aff}\subset\V$ be the class with affine collars on every compact interval $J\subset(0,\infty)$: on $\{M<\pm x<2M\}\times J$,
\[
 g=A_\pm(y)+xB_\pm(y)+R_\pm,\quad A_\pm,B_\pm\in L^2_{\loc}(0,\infty),\quad \norm{R_\pm}_{L^2}=o(M^{1/2}).
\]
Then $B_-=-B_+$, and the exact range of $B_+$ is
\begin{equation}\label{eq:slopes}
 \begin{cases}
 \Span\{1,y^{\ii e},y^{-\ii e}\},&e\neq0,\\
 \Span\{1,\log y,(\log y)^2\},&e=0.
 \end{cases}
\end{equation}
The map taking the slope modulo constants identifies $\V_{\rm aff}/(\K\cap\V_{\rm aff})$ with the indicated range modulo constants. No simultaneous arbitrary prescription of slopes and intercepts is asserted.
\end{theorem}

\begin{theorem}[One-strip critical test]\label{thm:C}
Fix a bounded open interval $J$ with closure in $(0,\infty)$, a real $\Psi\in C_c^\infty(J)$ with $\int\Psi\neq0$, $\psi=\Psi'$, and $\mu=\int x\psi(x)\dd x=-\int\Psi\neq0$. For $g\in\V$, let
\[
 Tg(y)=\int_J\psi(x)g(x,y)\dd x.
\]
The following are equivalent: $Pg=0$ on $\Omega$; $Tg\in H^1$ locally through $y=0$; $Tg\in H^{1/2}$ locally through $y=0$; $Tg$ has a finite one-sided essential limit at $0+$.
For every $0\leq s<1/2$, $Tg\in H^s$ locally near zero for all $g\in\V$. In particular $1/2$ is sharp. This is a detector within the global class $\V$, not a classification of arbitrary solutions on a strip.
\end{theorem}

\begin{theorem}[Quantitative endpoint law]\label{thm:D}
With Theorem~\ref{thm:C}'s hypotheses fix $T_0$ sufficiently large that $3\exp(-T_0)$ is inside the receiver interval. Set
\begin{equation}\label{eq:energy}
 \mathcal E_g(M)=\int_{T_0}^{T_0+M}\int_2^3
 \frac{|Tg(q\exp(-t))-Tg(\exp(-t))|^2}{(q-1)^2}\dd q\dd t.
\end{equation}
For $e\neq0$ decompose $g=f+C_+G_e+C_-G_{-e}$ with $f\in\K$, and set $K_e=\int_2^3 |q^{\ii e}-1|^2(q-1)^{-2}\dd q$. Then
\[
 \mathcal E_g(M)=|\mu|^2K_e(|C_+|^2+|C_-|^2)M+O(1).
\]
For $e=0$ decompose $g=f+C_1G_1+C_2G_2$ and set $K_{\log}=\int_2^3(\log q)^2(q-1)^{-2}\dd q$. If $C_2\neq0$,
\[
 \mathcal E_g(M)=\tfrac43 |\mu|^2K_{\log}|C_2|^2 M^3+O(M^2).
\]
If $C_2=0$, $\mathcal E_g(M)=|\mu|^2K_{\log}|C_1|^2M+O(1)$; if both coefficients vanish the energy has a finite limit. These positive constants and estimates are for fixed parameters; no uniformity as $e\to0$ is asserted.
\end{theorem}

\begin{theorem}[Axis-supported output subquotient]\label{thm:E}
Drop the separate-even and origin assumptions. Let
\[
 \W=\{g\in L^2_{\loc}(\Omega):P^2g=0,\ \supp(Pg)\subset\{xy=0\}\cap\Omega\},\quad
 \K_*=\{g\in L^2_{\loc}(\Omega):Pg=0\}.
\]
Then $P$ induces an isomorphism of $\W/\K_*$ onto the span of the four ray distributions
\begin{align*}
 H_+&=\mathbf1_{x>0}\delta(y),& H_-&=\mathbf1_{x<0}\delta(y),\\
 V_+&=\mathbf1_{y>0}\delta(x),& V_-&=\mathbf1_{y<0}\delta(x).
\end{align*}
In the sector $g(-x,y)=\epsilon_x g(x,y)$, $g(x,-y)=\epsilon_y g(x,y)$, its dimension is $\mathbf1_{\epsilon_x=-1}+\mathbf1_{\epsilon_y=-1}$. All output types have representatives satisfying (O1). In the odd-odd sector there is a representative with $Pg=\delta(x)$ whose receiver in every positive-$x$ strip is locally $H^1$ through $y=0$; therefore deck-even parity alone cannot replace separate evenness in Theorem~\ref{thm:C}. This is only the axis-supported-output subquotient, not the unrestricted odd-sector square kernel.
\end{theorem}

\section{Exhaustion of the even quotient}
Use the Fourier basis $\exp(2\ii m\theta)$, $m\in\mathbb Z$, for deck-even states, that is, states invariant under $(x,y)\mapsto(-x,-y)$. Separate evenness yields $u_{-m}=u_m$. Set $E=\partial_t$, $\nu=(E-1)/2$, and $p(z)=z^2+e^2/4$. Direct polar differentiation gives, for a smooth angular function $F$,
\begin{equation}\label{eq:polar}
 \begin{split}
 P[r^\lambda F(\theta)]={}&r^{\lambda-2}\big\{\tfrac12\sin(2\theta)[(\lambda(\lambda-2)+c)F-F'']\\
 &\hspace{39mm}+(\lambda-1)\cos(2\theta)F'\big\}.
 \end{split}
\end{equation}
Inserting $F=\exp(2\ii m\theta)$ gives the two shifts. Since the coefficients are smooth on the cylinder and polynomial in $E$, the identity extends to distributions:
\begin{equation}\label{eq:rec}
 Pg=\ii r^{-2}A(E)u,\quad
 (A(E)u)_n=p(\nu+n+1)u_{n+1}-p(\nu-n+1)u_{n-1}.
\end{equation}
The commutation $E\exp(-2t)=\exp(-2t)(E-2)$ gives $A(E-2)h=0$ for $h=A(E)u$. The angular coefficients of $h$ satisfy $h_{-m}=-h_m$, $h_0=0$. With $q=(E-3)/2$ the seed equations are $2p(q+1)h_1=0$, $p(q+2)h_2=0$, and the recurrence for $m\geq3$ reads
\begin{equation}\label{eq:seed}
 p(q+m)h_m=p(q-m+2)h_{m-2}.
\end{equation}
Induction, using commutation of polynomials in $E$, annihilates $h_m$ by the product of the factors $\big((E-(3-2j))^2+e^2\big)$ for positive $j\leq m$ of the same parity. The distributional solutions of a scalar constant-coefficient ODE are finite polynomial-exponential sums: factor the polynomial into first-order factors, use the identity $(E-\lambda)f=0\Rightarrow \exp(-\lambda t)f$ constant, and primary polynomial projections for distinct roots. Thus each fixed mode has roots
\begin{equation}\label{eq:roots}
 \lambda_j=3-2j\pm\ii e,
\end{equation}
with polynomial degree at most one when $e=0$.

\begin{lemma}[Common finite list]\label{lem:finite}
Under either origin condition only a common finite set of the indices $j$ in \eqref{eq:roots} can occur, for all angular modes.
\end{lemma}
\begin{proof}
Under (O1), test any fixed mode $u_m$, or $h_m$ with any fixed number of time derivatives, against a translated compactly supported smooth function $\varphi(t-t_0)$. Transferring derivatives to the test gives a bound $C_{m,\varphi}\exp(-\kappa t_0)$ as $t_0\to-\infty$. Under (O2), the test of $u_m$ corresponds in the original coordinates to $(2\pi)^{-1}r^{-2}\varphi(\log r-t_0)\exp(-2\ii m\theta)$, supported on a shrinking annulus. The distributional extension has some finite order $n$ on a fixed compact disk. Derivatives of this test of order at most $n$ are bounded by $C_{m,\varphi}\exp(-(2+n)t_0)$, giving the same kind of bound, including fixed time derivatives. This exponent is independent of the mode index.
For each fixed mode, write its annihilating polynomial as $Q(E)=\prod_\lambda (E-\lambda)^{d_\lambda}$ with distinct $\lambda$. The factors are pairwise coprime, so the polynomial Chinese remainder theorem supplies a projection $\pi_\lambda(E)$ congruent to $1$ modulo $(E-\lambda)^{d_\lambda}$ and to $0$ modulo each other factor. Acting on $h_m$ isolates that primary component. The projection order can depend on $m$; it only differentiates the fixed translated test and does not change its growth exponent. For a repeated root with a nonzero linear coefficient, one application of $E-\lambda$ extracts a pure exponential; otherwise no such application is needed. A nonzero exponential with real part below the common negative growth exponent contradicts the translated-test bound for a test with nonzero exponential moment. This excludes all sufficiently large $j$, uniformly as a set of root indices (no uniformity in the constants $C_{m,\varphi}$ is needed).
\end{proof}

With the finite root list, $h$ has a finite polynomial-exponential decomposition with angular distribution coefficients. To justify this reconstruction and the regularity used next, choose on a bounded open time interval smooth compactly supported tests dual to the finite family of time factors. They exist by invertibility of the Gram matrix of independent polynomial-exponentials against a positive interior smooth weight. Testing $h=A(E)u$ against each such function transfers at most two time derivatives onto the test, so the resulting angular coefficient is in $H^{-2}(S^1)$ by the local $L^2$ bound of $u$ and the order-two angular expression. Fourier uniqueness now gives the decomposition as a distribution on the cylinder.

For the highest time coefficient $H$ at a root $\lambda_j=3-2j+\ii b$, $b=\pm e$ (or $b=0$ in the repeated case), we have $A(\lambda_j-2)H=0$ in the odd angular sector. The recurrence \eqref{eq:seed} for this coefficient has exactly one possible seed, at $m=j$. Indeed its denominator $p(-j+\ii b/2+m)$ vanishes only there for positive integral $m$. The earlier coefficients vanish, as does the other parity; after a nonzero seed the outward numerators are nonzero. For $m>j$ along that parity the ratio is
\[
 \frac{H_m}{H_{m-2}}=\frac{p(-j+\ii b/2-m+2)}{p(-j+\ii b/2+m)}.
\]
Its modulus is $1+(4j-4)/m+O(m^{-2})$. Taking logarithms and summing along the step-two progression shows $|H_m|\sim C m^{2j-2}$ with $C>0$. For $j\geq2$, the squared $H^{-2}$ norm of this tail is comparable to $\sum m^{4j-8}$, which diverges. Thus all these highest coefficients vanish; at a repeated root descend to the constant coefficient and apply the same argument.

Only $\lambda_1=1\pm\ii e$ remains. At a simple root its odd angular kernel has dimension at most one by the seed recurrence. For the repeated root the highest coefficient has at most one degree of freedom and, after fixing it, differences of possible lower coefficients satisfy the homogeneous one-dimensional recurrence. Thus the range of $A(E)$ on the states under consideration has dimension at most two. Multiplication by the nonvanishing factor in \eqref{eq:rec} identifies its kernel with $\K$. This proves $\dim(\V/\K)\leq2$, with no assumption that the first output is itself locally $L^2$.

\section{Cartesian representatives and repeated-root limit}
Let $a_0$ be a complex root of $a_0(a_0-2)+c=0$. For $\operatorname{Re}z>3$ the following identities hold distributionally on $\Omega$:
\begin{align}
 P(r^{a_0}|xy|^z)&=z(z+a_0)r^{a_0}\sgn(xy)|xy|^{z-1},\label{eq:pow1}\\
 P(r^{a_0}\sgn(xy)|xy|^{z-1})&=(z-1)(z-1+a_0)r^{a_0}|xy|^{z-2}.\label{eq:pow2}
\end{align}
Indeed $\partial_x\partial_y r^{a_0}=a_0(a_0-2)xy r^{a_0-4}$, the potential cancels this part, the pure mixed derivative of $|xy|^z$ contributes $z^2/(xy)$ times the power, and the two cross terms contribute $a_0z/(xy)$. In this half-plane the boundary terms on the axes vanish. For the second identity the same computation uses the exponent $z-1$ and the sign factor. Near either axis on $\Omega$ the other coordinate is nonzero. The family of odd powers on the right of \eqref{eq:pow1} extends holomorphically to $\operatorname{Re}z>-1$ by pairing against the odd difference of the test, which is of first order in the transverse distance. The even family in \eqref{eq:pow2} extends meromorphically to that half-plane by subtracting the transverse constant term symmetrically, leaving a second-order remainder; the only possible pole there is $z=1$. Multiplication by $z-1$ cancels this pole. A partition of unity gives the identities by continuation throughout $\Omega$. This is the usual distributional power continuation \cite{Friedlander}; there is no product of singular distributions at the puncture.

For $b=\pm e\neq0$ use $a_0=1-\ii b$, $z=\ii b$. Then
\begin{equation}\label{eq:out}
 PG_b=\ii b\,r^{1-\ii b}\sgn(xy)|xy|^{\ii b-1}\neq0,\qquad P^2G_b=0.
\end{equation}
The first formula denotes the odd continued distribution, not an ordinary locally integrable function on the axes. The two outputs have different homogeneity degrees $-1\pm\ii e$ on any quadrant and are independent. Since $|G_b|=r$, both belong to $\V$ and are $L^2$ at the origin.

For $e=0$ let $b$ vary near zero, $c(b)=1+b^2$, and use
\[
 G(b)=r\exp(\ii b\ell),\qquad F(b)=r\cosh(b\theta_q),\qquad W(b)=G(b)-F(b).
\]
By \eqref{eq:polar} with $\lambda=1$, $P_{c(b)}F(b)=0$ in every quadrant. The even reflection is continuous at each axis and its tangential traces match, so no delta is created by the mixed derivative. The result holds on $\Omega$. Both families are locally $L^2$-holomorphic near $b=0$, including on compact disks: small complex powers of $r$ and of the distances to the axes and their log derivatives are integrable in squared modulus. Hence $P_{c(b)}^2W(b)=0$ by continuation and $W(0)=0$. Because $c'(0)=0$, differentiation once and twice gives $P_1^2 W'(0)=P_1^2 W''(0)=0$; the term from the second operator derivative multiplies $W(0)$. But $W'(0)=\ii G_1$, $W''(0)=-G_2$. Differentiation of the first output of $W$ yields
\[
 P_1G_1=\frac{r}{xy},\qquad P_1G_2=\frac{2r\ell}{xy},
\]
where the right sides are odd analytic continuations (the logarithmic output is defined by parameter differentiation). On a quadrant the outputs are independent since $\ell$ is nonconstant. The representatives satisfy (O1) and are $L^2$ near the origin. This supplies two independent classes in each parameter case; together with Section~3 this proves Theorem~\ref{thm:A}.

\section{Affine far fields}
For $f\in\K\cap\V_{\rm aff}$ set $f_M(z,y)=M^{-1}f(Mz,y)$, $1<z<2$. The assumed affine expansion yields strong $L^2$ convergence to $zB_+(y)$ on each such strip, and the scaled first equation is
\[
 \partial_z\partial_y f_M+M v(Mz,y) f_M=0.
\]
Here $Mv=O(M^{-2})$ uniformly on a compact positive $y$ interval. Distributional testing and passage to the limit give $B_+'=0$. Thus $B_+$ is constant on $(0,\infty)$. Uniqueness of the slope follows by subtracting two affine expansions and dividing their collar norms by $M^{3/2}$; the intercept disappears. After fixing the slope, division by $M^{1/2}$ also gives uniqueness of the intercept. Reflection then gives $B_-=-B_+$.

For $x>0$ and $y$ on a compact positive interval,
\begin{align*}
 G_b&=x y^{\ii b}(1+(y/x)^2)^{(1-\ii b)/2}=x y^{\ii b}+O(x^{-1}),\\
 G_1&=x\log y+O(x^{-1}),\qquad G_2=x(\log y)^2+O(x^{-1}).
\end{align*}
The bounds follow by Taylor expansion in $(y/x)^2$ and, for $G_2$, by $\theta_q^2=O((y/x)^2)$. The errors are uniform on each compact interval. The first-normal $r\cosh(e\theta_q)$ realizes slope $1$ and has error $O(x^{-1})$. All these functions belong to $\V_{\rm aff}$. Subtracting the unique quotient components of any $g\in\V_{\rm aff}$ leaves a first-normal in the same affine class and thus a constant slope. Independence of the three displayed basis slopes follows from distinct exponentials (or distinct polynomial degrees) in $\log y$. This proves Theorem~\ref{thm:B} including attainability and the quotient assertion.

\section{The local receiver and its sharp energy law}
Take $J,\Psi,\psi,\mu$ as in Theorem~\ref{thm:C}. For $f\in\K$, integration by parts gives, in distributions in the transverse variable,
\[
 (Tf)'=-\int_J\Psi(x)\partial_x\partial_y f(x,y)\dd x
      =\int_J\Psi(x)v(x,y)f(x,y)\dd x\in L^2_{\loc}.
\]
Indeed $v$ is bounded on the compact strip, and $Tf$ is itself locally $L^2$. Therefore $Tf$ is locally $H^1$ through $0$. This does not assume any pointwise trace of $f$. For the explicit representatives one has
\begin{equation}\label{eq:receiver}
 \begin{split}
 TG_b&=\mu|y|^{\ii b}+R_b,\\
 TG_1&=\mu\log|y|+R_1,\qquad
 TG_2=\mu(\log|y|)^2+R_2,
 \end{split}
\end{equation}
where each $R$ is locally $H^1$ through zero. To see this, use the exact formulas with $y/x$ small and $x$ restricted to $\supp\psi$. The smooth factors after subtracting the leading term give $O(y^2)$ for the oscillatory power, $O(y^2(1+|\log|y||^2))$ for the logarithmic cases. The respective derivative estimates are $O(|y|)$ and $O(|y|(1+|\log|y||^2))$. The square $\theta_q^2$ has the same nonsingular order. These errors extend continuously through zero with square-integrable weak derivatives; the bounds are uniform on the support. Integrating against $\psi$ gives \eqref{eq:receiver}.

Theorem~\ref{thm:A} thus writes the receiver of any $g\in\V$ as $S+R$, with $R\in H^1_{\loc}$ and $S$ a linear combination of precisely the two singular terms in \eqref{eq:receiver}. A nonconstant linear combination of $\exp(\pm\ii e\log y)$ is periodic in $\log y$ and has no finite essential limit at $0+$; a nonconstant polynomial in $\log y$ is unbounded there. Since $R$ has a continuous representative, the finite limit criterion is equivalent to vanishing of the quotient components.

For $0<s<1/2$, each of the singular functions in \eqref{eq:receiver} is locally in $H^s$. For positive pairs of coordinates near zero, first order them by the smaller coordinate $y$. When $|y'-y|<y/2$, use the derivative bound $C y^{-1}(1+|\log y|)$; integration in $y'$ against the Gagliardo kernel $|y'-y|^{-1-2s}$ bounds this part by the integral of $C y^{-2s}(1+|\log y|^2)$. For the complement $y'\geq3y/2$, the two function values are bounded by $C(1+|\log y|^2)$, so integration gives $C y^{-2s}(1+|\log y|^4)$. Both are integrable. Opposite-sign pairs reduce by evenness to the same magnitudes with a larger denominator. The case $s=0$ is immediate. This proves subcritical regularity, using the usual fractional Sobolev characterization \cite{DPV}.

At $s=1/2$ restrict the seminorm to positive pairs $y'=qy$, $2\leq q\leq3$, with $y=\exp(-t)$. The positive measure transforms to $\dd t\dd q/(q-1)^2$ in the reversed time orientation; this is exactly the part in \eqref{eq:energy}. By the one-dimensional $H^1$ estimate,
\[
 |R(q\exp(-t))-R(\exp(-t))|\leq C\exp(-t/2),\qquad 2\leq q\leq3.
\]
The squared remainder and the cross term with the singular difference (bounded by $C(1+|t|)$) are integrable over $[T_0,\infty)\times[2,3]$. Hence $\mathcal E_g(M)-\mathcal E_S(M)$ converges to a finite limit.

For $e\neq0$, put $A(q)=q^{\ii e}-1$. The singular difference is
\[
 \mu\big(C_+ A(q)\exp(-\ii et)+C_-\overline{A(q)}\exp(\ii et)\big).
\]
The diagonal terms integrate to the exact linear expression in Theorem~\ref{thm:D}, and the oscillatory cross integral is bounded because the time frequency is $2e\neq0$. The number $K_e$ is strictly positive because $q^{\ii e}$ is not identically one on an interval. For $e=0$ let $l=\log q$. The difference equals $\mu[C_1 l+C_2(l^2-2tl)]$. Its squared modulus is a quadratic polynomial in $t$ with leading coefficient $4|\mu C_2|^2l^2$. Time integration gives the asserted cubic law, or the linear law when $C_2=0$. Again $K_{\log}>0$. If both coefficients vanish the remainder bound gives a finite energy limit. This proves Theorem~\ref{thm:D}. In particular all nonzero quotient components give divergent energy, so no such component can have a receiver in $H^{1/2}$. The converse follows from $H^1$, completing Theorem~\ref{thm:C}. The restricted energy need not detect jumps in other parity sectors; nor is the bounded oscillatory correction for $e\neq0$ asserted to converge.

\begin{corollary}[Exact singular energy and finite part]\label{cor:finitepart}
Keep the hypotheses and normalization of Theorems~\ref{thm:C} and \ref{thm:D}, with $T_0>0$ chosen sufficiently large. Write $Tg=S+R$ as above, where
\[
 S(y)=\begin{cases}
 \mu(C_+|y|^{\ii e}+C_-|y|^{-\ii e}),&e\ne0,\\
 \mu(C_1\log|y|+C_2(\log|y|)^2),&e=0,
 \end{cases}
 \qquad R\in H^1_{\loc}.
\]
Write $\mathcal E_S$ for \eqref{eq:energy} with $Tg$ replaced by $S$. There exists a real finite constant $C_R$ such that
\begin{equation}\label{eq:finitepart}
 \mathcal E_g(M)=\mathcal E_S(M)+C_R+
 \begin{cases}
 O(\exp(-M/2)),&e\ne0\ \text{or }(e=0,\ C_2=0),\\
 O((1+M)\exp(-M/2)),&e=0,\ C_2\ne0.
 \end{cases}
\end{equation}
For $e\ne0$ set $J_e=\int_2^3(q^{\ii e}-1)^2(q-1)^{-2}\dd q$. The exact singular energy is
\begin{equation}\label{eq:fullsimple}
\begin{split}
 \mathcal E_S(M)=|\mu|^2\bigg[&K_e(|C_+|^2+|C_-|^2)M\\
 &+2\operatorname{Re}\left(C_+\overline{C_-}J_e\,
 \frac{\exp(-2\ii eT_0)(1-\exp(-2\ii eM))}{2\ii e}\right)\bigg].
\end{split}
\end{equation}
For $e=0$ let $K_j=\int_2^3(\log q)^j(q-1)^{-2}\dd q$ for $j=2,3,4$, and $B=C_1-2T_0C_2$. Then
\begin{equation}\label{eq:fulldouble}
\begin{split}
 \mathcal E_S(M)=|\mu|^2\big[&\tfrac43 K_2|C_2|^2M^3\\
 &-2(K_2\operatorname{Re}(B\overline{C_2})+K_3|C_2|^2)M^2\\
 &+(K_2|B|^2+2K_3\operatorname{Re}(B\overline{C_2})+K_4|C_2|^2)M\big].
\end{split}
\end{equation}
Here $K_2=K_{\log}$. The expressions \eqref{eq:fullsimple} and \eqref{eq:fulldouble} are exact for $M\geq0$. All parameters, the receiver, and the initial scale are fixed; no uniform estimate as $e\to0$ is asserted.
\end{corollary}
\begin{proof}
Put $\Delta_q U(t)=U(q\exp(-t))-U(\exp(-t))$ and $w(q)=(q-1)^{-2}$. Choose a closed transverse interval through zero on which $R\in H^1$ and which contains both arguments for $t\geq T_0$. By the absolutely continuous representative and Cauchy--Schwarz,
\[
 |\Delta_q R(t)|\leq \norm{R'}_{L^2}\sqrt{q-1}\exp(-t/2).
\]
The difference of squared moduli is bounded by $2|\Delta_q S||\Delta_q R|+|\Delta_q R|^2$. Since $q\in[2,3]$, the singular difference is uniformly bounded for distinct roots or a single logarithm, and is $O(1+t)$ for a quadratic logarithm. Thus the real integral
\[
 C_R=\int_{T_0}^{\infty}\int_2^3 w(q)
 \big(|\Delta_q(S+R)|^2-|\Delta_q S|^2\big)\dd q\dd t
\]
converges absolutely. Estimating its tail starting at $T_0+M$ by integrating $\exp(-t/2)$ or $(1+t)\exp(-t/2)$ proves \eqref{eq:finitepart}. The constant can depend on the full receiver, not only on its quotient coefficients.

For distinct roots, put $A(q)=q^{\ii e}-1$. Multiplication of the singular difference by its conjugate gives the diagonal terms $K_e(|C_+|^2+|C_-|^2)$ and the cross term $2\operatorname{Re}(C_+\overline{C_-}J_e\exp(-2\ii et))$, with the common factor $|\mu|^2$. Its exact time integral is \eqref{eq:fullsimple}; in particular $J_e$ is a complex moment, not the real moment $K_e$. For the repeated root write $l=\log q$ and $t=T_0+\tau$. The singular difference equals $\mu l(B+C_2 l-2C_2\tau)$. Integrating its squared modulus in $\tau\in[0,M]$ gives \eqref{eq:fulldouble}. The latter polynomial is nonnegative for $M\geq0$ because it is an integral of a squared modulus. These formulas include zero modes and the single-logarithm case. Only subtracting the entire singular expression, not just its leading order, ensures a finite limit in general.
\end{proof}

\begin{remark}[Receiver normalization]
The condition $\mu\ne0$ is essential even if $\int\psi=0$. For example, take a nonzero $\chi\in C_c^\infty(J)$ and $\psi=\chi''$. Then $\int\psi=\int x\psi=0$. The expansions leading to \eqref{eq:receiver} have vanishing singular terms for every representative in Theorem~\ref{thm:A}, leaving a locally $H^1$ receiver although the first output of either nonzero representative is not zero. The example uses the same global state class; it is distinct from the loss of detection when parity is weakened in Theorem~\ref{thm:E}.
\end{remark}

\section{Axis-supported distributions and the role of parity}
We prove Theorem~\ref{thm:E}. First consider a rectangle $I\times(-d,d)$ with closure away from the puncture and $I$ lying strictly on one side of $x=0$. Put $h=Pg$, and for $\phi\in C_c^\infty(I)$ define the distribution $h_\phi$ in $y$ by $h_\phi(\eta)=h(\phi\otimes\eta)$. Then
\begin{equation}\label{eq:projected}
 h_\phi=-\frac{\dd}{\dd y}\int_I\phi'(x)g(x,y)\dd x
             +\int_I\phi(x)v(x,y)g(x,y)\dd x.
\end{equation}
Both integrals are locally $L^2$ in $y$. Consequently $h_\phi\in H^{-1}_{\loc}$, regardless of whether $P^2g=0$. If $h$ is supported on the axes, then $h_\phi$ is supported at $0$. The structure theorem for point-supported distributions \cite{Friedlander} expresses it as a finite linear combination of derivatives of the Dirac distribution. After multiplication by a cutoff equal to one at zero, it lies in $H^{-1}(\R)$ by \eqref{eq:projected}. The Fourier transform of a finite delta-derivative sum is a polynomial; a nonzero polynomial of degree at least one has divergent squared integral with weight $(1+\xi^2)^{-1}$. Thus only the zeroth-order delta is possible. Fix a test $\eta_0$ equal to one near $0$. The map $\phi\mapsto h(\phi\otimes\eta_0)$ defines a distribution $a_I$ on $I$, and testing on tensor products gives $h=a_I(x)\delta(y)$ locally. The equality extends to all tests by density of finite tensor sums in the test-function topology, for example by a rapidly converging Fourier expansion after localization to a larger interior rectangle. The vertical-axis argument interchanges $x,y$.

This also gives a local safeguard for the even-even classification: if $g$ is even in $y$, $h$ is odd in $y$, whereas $a_I(x)\delta(y)$ is even. Hence $h$ vanishes on that rectangle when its support is on the axis. In particular two outputs of even-even locally $L^2$ states which agree off the axes also agree on $\Omega$. This is not an alternative exhaustion proof for arbitrary global outputs.

For $g\in\W$, $Ph=0$. Since $v(x,0)=0$ and the potential is smooth on the rectangle, $P(a_I(x)\delta(y))=a_I'(x)\delta'(y)$. Testing with a transverse function with nonzero first derivative at zero gives $a_I'=0$. Overlapping intervals therefore give one constant on each horizontal ray, and similarly on each vertical ray. The four ray distributions in Theorem~\ref{thm:E} are independent by disjoint-ray tests, and each is annihilated by $P$ on $\Omega$. There is no additional point-supported term at the omitted intersection. It remains to prove attainability by $L^2_{\loc}$ states.

Let $k=|e|$. On $0\leq\theta\leq\pi/2$ define
\begin{equation}\label{eq:Cj}
 (C_0(\theta),C_1(\theta))=
 \begin{cases}
 \displaystyle\frac{(\sinh(k(\pi/2-\theta)),\sinh(k\theta))}{\sinh(k\pi/2)},&k>0,\\[2mm]
 (1-2\theta/\pi,\;2\theta/\pi),&k=0.
 \end{cases}
\end{equation}
They solve $C_j''=e^2 C_j$ and have boundary pairs $(1,0)$ and $(0,1)$. By \eqref{eq:polar} at $\lambda=1$ the functions $rC_j(\theta_q)$ are first-kernel solutions on open quadrants (reflection changes the sign of $P$ but preserves the zero equation). They are smooth up to either ray away from the origin and are $O(r)$. Define a state supported on just one quadrant, by one of these functions with the indicated sign:
\begin{center}
\begin{tabular}{lll}
\toprule
Desired output & Open quadrant & State on that quadrant\\
\midrule
$H_+$ & $(+,+)$ & $r C_0(\theta_q)$\\
$H_-$ & $(-,+)$ & $-r C_0(\theta_q)$\\
$V_+$ & $(+,+)$ & $r C_1(\theta_q)$\\
$V_-$ & $(+,-)$ & $-r C_1(\theta_q)$\\
\bottomrule
\end{tabular}
\end{center}
The state is zero elsewhere, up to values on the axes. On a rectangle crossing the horizontal ray, the distributional mixed derivative of a piecewise smooth state is its piecewise classical mixed derivative plus
\[
 \partial_x\big(g(x,0+)-g(x,0-)\big)\delta(y).
\]
This follows by first differentiating in $y$ and then in the tangential variable $x$. There is a corresponding vertical formula. The potential contributes no delta. In the table the trace on one ray is $\pm |x|$ or $\pm |y|$ and is zero on the other adjacent ray. The jump derivatives yield exactly the listed outputs. The states are locally bounded and locally $L^2$ even at the origin, satisfy (O1) with $\kappa=0$, and solve $P^2g=0$ on $\Omega$ because the first outputs are annihilated by $P$. This proves surjectivity of the output map. Its kernel is precisely $\K_*$, proving the four-dimensional isomorphism.

Let $R_x,R_y$ denote coordinate reflections. The expression $P$ reverses each parity, intertwining the projector $(I+\epsilon_x R_x)(I+\epsilon_y R_y)/4$ with the opposite-parity projector. For horizontal outputs the transverse $y$ parity is even; hence they occur only for $\epsilon_y=-1$ and have coefficient relation $h_-=-\epsilon_x h_+$. Similarly vertical outputs require $\epsilon_x=-1$ and $v_-=-\epsilon_y v_+$. These conditions leave exactly the stated dimensions; all are attained by parity projection of the constructed states. In particular in the odd-odd sector the states
\[
 U_H=\tfrac12\sgn(xy)rC_0(\theta_q),\qquad
 U_V=\tfrac12\sgn(xy)rC_1(\theta_q)
\]
have first outputs $PU_H=\delta(y)$ and $PU_V=\delta(x)$ on $\Omega$. Indeed the jumps across $y=0$ are $xC_j(0)$ and across $x=0$ are $yC_j(\pi/2)$, so the tangential derivatives give the claimed constants. These states do not exhaust the unrestricted odd-odd square kernel.

For every receiver supported at positive $x$, $U_V$ is continuous across $y=0$ on that strip since $C_1(0)=0$. The one-sided transverse derivatives are locally bounded. Thus $TU_V$ is locally $H^1$ through zero even though $PU_V=\delta(x)\neq0$. This is a counterexample to the one-strip implication under deck parity alone (both odd-odd and even-even states are deck-even). Furthermore $TU_H$ has a finite positive-side limit and bounded same-sign energy \eqref{eq:energy}: its positive-side restriction is smooth to zero. Yet the jump across zero is $\mu\neq0$, and the full $H^{1/2}$ seminorm diverges by integration of the cross-sign difference over arbitrarily small positive and negative pairs. This proves the final assertion of Theorem~\ref{thm:E} and explains why Theorems~\ref{thm:C}--\ref{thm:D} retain separate evenness. No origin-growth assumption was used in the exhaustion of the axis-supported output class.

\section{Conclusion and limitations}
The five main theorems and Corollary~\ref{cor:finitepart} concern a fixed homogeneous differential expression on the punctured plane. Their scope is independent of any physical source, and the algebraic quotient uses no closed-operator or self-adjoint realization. The even-sector exhaustion uses the origin assumption and full distributional equation across characteristic axes. The axis-supported classification does not require origin growth, but is not a classification of every unrestricted odd-sector state. The receiver criterion is sharp for the specified global class and fixed parameter, not a uniform estimate for arbitrary strip states or coalescing roots. In particular we do not infer existence or convergence of actual normalized source profiles, global source matching, boundary capacity, or fourth-order essential self-adjointness. 

\paragraph{AI assistance and verification status.} OpenAI ChatGPT was used extensively for mathematical development, counterexample exploration, writing, editing, symbolic checks and internal proof reconstruction. The text is primarily AI-generated. Internal AI-assisted adversarial reconstruction of the five main theorems in the earlier draft identified no substantive correction; the finite-part corollary was added from a supplementary internal derivation. This was neither independent external human peer review nor formal proof verification. Finite computational checks are supplementary. The literature comparison is limited; no comprehensive priority clearance is claimed.

\paragraph{Author contribution and disclosures.} The author directed the work, reviewed its main claims and limitations, and reports a reasonable belief in their correctness. The author reports understanding the main claims in outline, not personal verification of every proof. No research funding or competing interests are reported. The author confirms publication rights and has selected the Creative Commons Attribution 4.0 International license (\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}) for this preprint.

\begingroup
\small\raggedright

\endgroup
\end{document}